\documentclass[11pt,a4paper]{article}
\usepackage[margin=28mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{nicefrac}
\usepackage{booktabs,tabularx,array,enumitem}
\usepackage[hidelinks]{hyperref}
\usepackage{cleveref}
\usepackage{mathrsfs}
\usepackage{bm}
\allowdisplaybreaks
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}\newtheorem{remark}[theorem]{Remark}
\newcommand{\Z}{\mathbb Z}

\newcommand{\OPT}{\mathrm{OPT}}
\newcommand{\eps}{\varepsilon}
\newcommand{\D}{\Delta}
\newcommand{\one}{\mathbf 1}
\newcommand{\poly}{\operatorname{poly}}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\set}[1]{\{#1\}}
\newcommand{\RR}{\mathsf R}
\newcommand{\DD}{\mathsf D}
\newcommand{\MM}{\mathsf M}
\usepackage{todonotes}

\title{\bfseries Resource Augmentation for Two-Stage Integer Programming:\\ Multiplicative Schemes, Additive Barriers, and Coefficient Signs}
\author{%
\begin{tabular}{@{}c@{\hspace{0.04\textwidth}}c@{}}
\makebox[0.46\textwidth]{Hua Chen} &
\makebox[0.46\textwidth]{Lin Chen} \\[2pt]
\normalsize Zhejiang University of Technology, China &
\normalsize Zhejiang University, China \\[12pt]
Klaus Jansen &
Corinna Wambsganz \\[2pt]
\normalsize Kiel University, Germany &
\normalsize Kiel University, Germany
\end{tabular}%
}
\date{13 October 2026}
\begin{document}
\maketitle
\begin{abstract}
We study resource augmentation for two-stage integer programs with explicitly listed scenarios, a small number of global variables, and either packing, covering, or equality constraints. The output must be integral, obey the original variable bounds, and achieve an objective value no worse than the exact optimum; only right-hand sides may be violated. For nonnegative constraint matrices, relative row error $\varepsilon b$ admits algorithms whose parameter factors are independent of the largest matrix coefficient $\Delta$. When each scenario has at most $s$ local variables, our combined shared-grid and fixed-dimensional algorithm runs in $(r/\varepsilon+2)^r(s+1)^{O(s+1)}\poly(L)$ time, irrespective of the number of rows per scenario. When each scenario instead has at most $t$ rows, the few-row resource-augmentation method of Brinkop et al. yields $(2r/\varepsilon+2)^r2^{(t/\varepsilon)^{O(t)}}\poly(L)$ time even with arbitrarily many local variables. We prove both bounds for nonnegative packing and equality and extend them to instances without explicit variable caps when the optimum is finite.

For nonnegative covering, exact feasibility is elementary. An objective-preserving relative scheme based on geometric boxes has a parameter factor times $L^{O(r+1)}$ (an XP bound). Conversely, additive row error $\varepsilon\Delta$ does not admit parameter-only polynomial-time optimization schemes even for nonnegative packing and covering, or approximate nonnegative equality feasibility, unless $\mathrm P=\mathrm{NP}$. A sharper always-feasible nonnegative equality-optimization obstruction uses one global variable, seven rows, and eleven local variables per scenario. With arbitrary signed coefficients, even combined relative-plus-additive row error is impossible at fixed block dimensions; a separate obstruction has all equality right-hand sides equal to one. We give detailed proofs, compare the error models, and distinguish the relative-covering case left open here from the established results. No assertion of novelty over the literature is intended.
\end{abstract}

\section{Introduction}
Two-stage integer programming couples many otherwise independent scenario programs through a short vector of first-stage variables. Exact algorithms exploit block structure but, in general, their parameter factors depend on matrix coefficients \cite{Klein22,CslovjecsekESA21,CslovjecsekLarge25,EisenbrandRothvoss26,Ligthart26}. This paper asks how much of that dependence disappears if an integral solution is allowed to violate a constraint by a small, explicitly quantified amount while maintaining an objective value at least as good as the original optimum.

The distinction between relative and additive violation is decisive. For nonnegative packing and equality systems, each positive term in a row of a feasible solution is bounded by that row's right-hand side. Consequently, moving one shared coordinate by a fraction of its feasible range causes a controlled \emph{relative} error. This gives a small grid in the shared-variable space, with no numerical dependence on the coefficient bound. By contrast, signed coefficients can cancel, and a small \emph{additive} allowance relative to the largest coefficient does not necessarily permit such rounding.

Our positive results combine two complementary devices: objective-favorable coordinatewise rounding on a short grid and independent scenario optimization. In one regime we optimize the local programs exactly, using a fixed-variable-dimension algorithm \cite{Kannan87}. In the other we invoke the few-row approximate integer-programming theorem of Brinkop, Chen, Chen, Jansen, and Zhang \cite{Brinkop26}; it permits arbitrarily many local variables but needs a careful normalization and a separate accounting of the rounding error. The latter also extends, by a direct slack construction, from equality to nonnegative packing. In their conclusion, Brinkop et al.~\cite{Brinkop26} ask whether similar approximation results can be obtained for two-stage stochastic IPs.

The lower bounds require care about the promise made to an approximation algorithm. For nonnegative packing and covering optimization, our constructions are always feasible with finite optimum. For equality optimization, an independent, sharper additive construction has the same property. The approximate-equality feasibility lower bound is a different, feasibility-oriented statement. The signed lower bound applies even to feasibility with a zero objective and to a more generous combined error allowance.

\paragraph{Scope.} We use the published theorem of \cite{Brinkop26} as an external ingredient, rather than presenting it as a new proof. We distinguish structural assumptions, objective guarantees, and feasibility promises when comparing theorem strengths. The results concern linear objectives and explicit scenario lists, not arbitrary nonlinear objectives or sampled scenarios.

\section{Model, guarantees, and a summary}\label{sec:model}
There are $N\ge1$ scenarios, a common vector $x\in\Z_{\ge0}^{r}$, and scenario-local vectors $y_i\in\Z_{\ge0}^{s_i}$. Scenario $i$ imposes $t_i$ constraints
\begin{equation}\label{eq:blocks}
 A_i x+B_i y_i\ \bowtie\ b_i,\qquad \bowtie\in\set{\le,\ge,=},\qquad i\in[N].
\end{equation}
Here $A_i\in\Z^{t_i\times r}$, $B_i\in\Z^{t_i\times s_i}$, and $b_i\in\Z^{t_i}$. We write $[n]=\{1,\ldots,n\}$ for a nonnegative integer $n$. Write $s=\max_i s_i$, $t=\max_i t_i$, and $k=\max\set{r,s,t}$. The linear objective is
\begin{equation}\label{eq:objective}
 F(x,y)=c^{\mathsf T}x+\sum_{i=1}^N d_i^{\mathsf T}y_i.
\end{equation}
Unless noted, proofs use minimization; maximization follows by negating the objective. The \emph{box model} imposes finite integral bounds $0\le x\le u^0$ and $0\le y_i\le u^i$, encoded in binary. The \emph{no-caps model} does not give explicit upper bounds. Both use exact nonnegativity and integrality.

Let $L$ be the binary encoding length of the whole explicitly listed instance, including rational accuracy $0<\eps<1$ and the rational objective coefficients, and set
\[
 \D=\max_i\set{\norm{A_i}_\infty,\norm{B_i}_\infty}.
\]
We use $\norm{M}_\infty$ for the largest absolute \emph{entry} of a matrix. We set the largest-entry norm to zero for an empty matrix. Integer data simplify the additive discussion. The positive relative schemes also work for rational coefficients: multiply each row by a positive common denominator (which preserves its relative tolerance) before preprocessing.

For an allowance $\eta\ge0$ the output must satisfy, componentwise,
\begin{equation}\label{eq:allowance}
\begin{array}{rll}
\text{packing:}& A_i\hat x+B_i\hat y_i\le b_i+\eta_i,\\
\text{covering:}& A_i\hat x+B_i\hat y_i\ge b_i-\eta_i,\\
\text{equality:}& |A_i\hat x+B_i\hat y_i-b_i|\le\eta_i.
\end{array}
\end{equation}
The three principal rowwise allowances are
\begin{equation}\label{eq:error-models}
 \RR:\ \eta_{ih}=\eps |(b_i)_h|,\qquad
 \DD:\ \eta_{ih}=\eps\D,\qquad
 \MM:\ \eta_{ih}=\eps\bigl(|(b_i)_h|+\D\bigr).
\end{equation}
For nonnegative matrices, packing and equality feasibility require $b_i\ge0$; a covering row with nonpositive right-hand side is redundant. Thus, for rows with nonnegative right-hand side, relative error for nonnegative packing means at most $(1+\eps)b_i$, relative error for covering means at least $(1-\eps)b_i$, and equality has a two-sided band. Covering rows with negative right-hand sides can simply be deleted.

\begin{definition}[Resource-augmentation guarantee]\label{def:guarantee}
On every exactly feasible instance with finite optimum, an optimization scheme must output integral variables satisfying the \emph{original variable domain}, \cref{eq:allowance}, and $F(\hat x,\hat y)\le\OPT$, where $\OPT$ is the exact minimum under \cref{eq:blocks}. A feasibility scheme must return an allowable integral point in the original variable domain on each exactly feasible instance. On an exactly infeasible instance it may either return such a point (if one exists) or report exact infeasibility; in particular, it must report infeasibility if no allowable point exists. This is a gap-feasibility guarantee, not a requirement to decide exact feasibility. A parameterized scheme has running time $f(\text{parameters})L^{O(1)}$, with an exponent independent of those parameters.
\end{definition}
The objective condition is intentionally asymmetric: the resource-augmented solution may have smaller cost than the true optimum. The optimization hardness results use this requirement; the feasibility hardness results require no objective guarantee. The optimization reductions do not in general establish hardness under an additional multiplicative loss in objective value; the zero-optimum reductions in \cref{thm:sharp-add,thm:rhs1} are exceptions. All polynomial-time hardness statements are for deterministic algorithms. For gap-based optimization reductions, the algorithm may be run with its claimed time bound as a cutoff and its output checked for integrality, the original variable domain and the allowed residuals: on exactly feasible instances with the zero objective it must succeed, whereas on instances with no allowable point it cannot produce a valid output.

\begin{table}[htbp]
\centering\small
\caption{Conclusions for optimization with objective no worse than $\OPT$ and running time $f(k,1/\eps)L^{O(1)}$. ``Hard'' means that such a scheme would imply $\mathrm P=\mathrm{NP}$. ``XP'' means an XP scheme is proved but the FPT status is left open here. Both variable-domain models are covered.}\label{tab:optim}
\begin{tabular}{@{}lllll@{}}\toprule
Coefficients & Constraint type & Exact & Relative $\RR$ & Additive $\DD$ / mixed $\MM$ \\\midrule
Nonnegative & Packing & Hard & FPT & Hard / FPT \\
Nonnegative & Equality & Hard & FPT & Hard / FPT \\
Nonnegative & Covering & Hard & XP & Hard / XP \\
Signed & Packing & Hard & Hard & Hard / Hard \\
Signed & Equality & Hard & Hard & Hard / Hard \\
Signed & Covering & Hard & Hard & Hard / Hard \\\bottomrule
\end{tabular}
\end{table}
\begin{table}[htbp]
\centering\small
\caption{Pure feasibility under the gap-feasibility convention of \cref{def:guarantee}. Here $\mathrm P$ denotes exact polynomial-time feasibility.}\label{tab:feas}
\begin{tabular}{@{}lllll@{}}\toprule
Coefficients & Constraint type & Exact & Relative $\RR$ & Additive $\DD$ / mixed $\MM$ \\\midrule
Nonnegative & Packing & $\mathrm P$ & $\mathrm P$ & $\mathrm P$ / $\mathrm P$ \\
Nonnegative & Covering & $\mathrm P$ & $\mathrm P$ & $\mathrm P$ / $\mathrm P$ \\
Nonnegative & Equality & Hard & FPT & Hard / FPT \\
Signed & Packing & Hard & Hard & Hard / Hard \\
Signed & Covering & Hard & Hard & Hard / Hard \\
Signed & Equality & Hard & Hard & Hard / Hard \\\bottomrule
\end{tabular}
\end{table}
For the nonnegative $\RR$ and $\MM$ FPT entries, \emph{either} $s$ or $t$ may be bounded, together with $r$. This is stronger than the table's symmetric parameter $k$. We give the precise alternatives in \cref{sec:positive}. The nonnegative equality feasibility entries follow by using the corresponding optimization algorithms with zero objective. For the covering XP entry, the proof uses the bounded-local-variable alternative.

\section{A short grid in the shared-variable space}\label{sec:grid}

We begin with nonnegative packing and equality systems. The purpose of the next lemma is to replace an arbitrary exact optimum by a nearby first-stage point in a grid of size independent of $\D$ and the numerical upper bounds, without making its first-stage objective worse.

We may report infeasibility immediately if a packing or equality row has negative right-hand side. For the remaining instances, for each $j\in[r]$, define
\begin{equation}\label{eq:implicitU}
 U_j=\min\left\{u^0_j,\ \min_{(i,h):(A_i)_{hj}>0}
 \left\lfloor\frac{(b_i)_h}{(A_i)_{hj}}\right\rfloor\right\},
\end{equation}
ignoring an empty inner minimum. In the no-caps case omit $u^0_j$. If no bound is obtained for some shared coordinate because its column is zero, the zero-column rule in \cref{lem:nocaps} applies. For each exact feasible point $x_j\le U_j$ and
\begin{equation}\label{eq:contribution}
 (A_i)_{hj}U_j\le (b_i)_h\quad\text{whenever }(A_i)_{hj}>0.
\end{equation}

\begin{lemma}[Objective-favorable shared grid]\label{lem:grid}
Suppose finite $U\in\Z_{\ge0}^r$, $r\ge1$, and $\theta\in(0,1)$. Let
\[
 h_j=\left\lfloor\frac{\theta U_j}{r}\right\rfloor+1,
 \quad G_j=\set{q h_j:q\in\Z,\ 0\le q\le\lfloor U_j/h_j\rfloor}\cup\set{U_j},
 \quad G=\prod_{j=1}^r G_j.
\]
Then $|G|<(r/\theta+2)^r$. For every integral $x\in[0,U]$ and cost vector $c$ there exists $g\in G$ such that
\begin{equation}\label{eq:grid-guarantees}
 c^{\mathsf T}g\le c^{\mathsf T}x,\qquad
 |g_j-x_j|\le h_j-1\le\frac{\theta U_j}{r}.
\end{equation}
If $U$ is defined by \cref{eq:implicitU}, then for every scenario
\begin{equation}\label{eq:grid-row}
 |A_i(g-x)|\le\theta b_i.
\end{equation}
\end{lemma}
\begin{proof}
There are at most $\lfloor U_j/h_j\rfloor+2<r/\theta+2$ grid points on coordinate $j$ (the endpoint may be repeated); the case $U_j=0$ is immediate. If $c_j\ge0$, round $x_j$ down to its neighboring grid point, while if $c_j<0$ round up. The grid contains both endpoints, so these moves are possible and individually do not increase the objective. Since the points are integral and neighboring gaps have length at most $h_j$, the moved distance is at most $h_j-1$, proving \cref{eq:grid-guarantees}. For any row $(i,h)$, use nonnegativity and \cref{eq:contribution}:
\[
 |(A_i)_{h,\cdot}(g-x)|\le\sum_{j=1}^r(A_i)_{hj}|g_j-x_j|
 \le\frac\theta r\sum_{j=1}^r(A_i)_{hj}U_j
 \le\theta (b_i)_h.
\]
The final inequality holds because each summand is bounded by the same right-hand side and there are $r$ summands. Rows with zero right-hand side are satisfied with zero rounding error.
\end{proof}

\begin{remark}[Grid size]
The grid in \cref{lem:grid} has fewer than $(r/\theta+2)^r$ points even if the coordinate ranges are extremely large. This is the key reason that the parameter factor of the subsequent algorithms is independent of the coefficient magnitude and binary upper-bound values.
\end{remark}

\section{Relative schemes for packing and equality}\label{sec:positive}

\subsection{Few local variables: exact local optimization}
To establish the objective guarantee, consider an optimal solution of the original problem. The grid lemma guarantees the existence of a grid point at which the shared-variable cost is no greater and the original local solutions remain feasible for the corresponding local integer programs with relaxed constraints. Exact optimization of these local problems therefore produces a candidate whose objective value is no greater than the original optimum. Selecting the best candidate over all grid points preserves this guarantee.

\begin{theorem}[Fixed local dimension]\label{thm:fixed-col}
For nonnegative two-stage packing or equality with $r$ global  variables and at most $s$ local variables per scenario, a relative resource-augmentation solution satisfying \cref{def:guarantee} can be computed in time
\begin{equation}\label{eq:fixed-col-time}
 \left(\frac r\eps+2\right)^r(s+1)^{O(s+1)}L^{O(1)}.
\end{equation}
Here $L$ denotes the total binary encoding length of the input,
including all scenario matrices, right-hand sides, objective
coefficients, variable bounds (when specified), and the accuracy
parameter $\varepsilon$. 
The number of rows per scenario is unrestricted. This holds both with finite upper bounds on all variables and, for feasible instances of finite optimum, without explicit variable upper bounds. The same schemes satisfy mixed allowance $\MM$.
\end{theorem}
\begin{proof}
We first prove the result for equality constraints, and then treat
packing constraints.

\vspace{8pt}
\noindent\textbf{Equality constraints.}
We begin with instances having finite upper bounds on all variables
and assume that $r\ge 1$. As in \cref{sec:grid}, we report infeasibility if any right-hand side is negative.

\vspace{7pt}
\noindent\emph{Algorithm.}
For each global coordinate $j\in[r]$, compute
\[
U_j=
\min\left\{
u_j^0,\;
\min_{\substack{i,h : (A_i)_{hj}>0}}
\left\lfloor\frac{(b_i)_h}{(A_i)_{hj}}\right\rfloor
\right\},
\]
where an empty inner minimum is ignored.
Nonnegativity implies that every exactly feasible solution satisfies
$x_j\le U_j$. In particular, these additional upper bounds do not
exclude any optimal solution of the original problem.

Apply Lemma~\ref{lem:grid} with $\theta=\varepsilon$ to construct the grid $G$.
For each $g\in G$ and each scenario $i\in[N]$, solve the following
local integer program exactly:
\begin{equation}
\begin{aligned}
\min\quad & d_i^\top y_i\\
\text{s.t.}\quad
&(1-\varepsilon)b_i-A_i g
   \le B_i y_i
   \le (1+\varepsilon)b_i-A_i g,\\
&0\le y_i\le u^i,\qquad y_i\in\mathbb Z^{s_i}.
\end{aligned}
\label{eq:thm41-equality-local}
\end{equation}
Once $g$ is fixed, the local programs involve disjoint sets of
variables and can therefore be optimized independently.
Discard $g$ if any of these local programs is infeasible.
Otherwise, let $\widehat y_i(g)$ be an optimal solution of
\eqref{eq:thm41-equality-local} and retain the candidate
$
\bigl(g,\widehat y_1(g),\ldots,\widehat y_N(g)\bigr).
$ 
Considering all $g\in G$, among all retained candidates, return one minimizing
$c^\top g+\sum_{i=1}^N d_i^\top\widehat y_i(g).$ 

The objective analysis below shows that at least one candidate is
retained whenever the original instance is feasible. If none is retained, report original infeasibility.

\vspace{7pt}
\noindent\emph{Integrality, variable bounds, and constraint violation.}
Every grid point is integral and satisfies
$0\le g\le U\le u^0$.
Each local solution $\widehat y_i(g)$ is also integral and satisfies
its original bounds $0\le\widehat y_i(g)\le u^i$.
Furthermore, the constraints in \eqref{eq:thm41-equality-local} imply 
$
(1-\varepsilon)b_i
\le A_i g+B_i\widehat y_i(g)
\le (1+\varepsilon)b_i.
$ 
Thus every retained candidate satisfies the required relative
constraint violation.
This also covers rows with zero right-hand side, for which the
corresponding equality is satisfied exactly.

\vspace{7pt}
\noindent\emph{Objective guarantee.}
For the analysis, consider an optimal solution
$(x^*,y_1^*,\ldots,y_N^*)$ of the original problem.
By Lemma~\ref{lem:grid}, there exists a grid point $g^*\in G$ such that
\[
c^\top g^*\le c^\top x^*,
\qquad
|A_i(g^*-x^*)|\le\varepsilon b_i,
\quad\text{for every }i\in[N].
\]
Since the original solution satisfies
$A_i x^*+B_i y_i^*=b_i$, we obtain
\[
|A_i g^*+B_i y_i^*-b_i|
=
|A_i(g^*-x^*)|
\le\varepsilon b_i.
\]
Equivalently,
$$
(1-\varepsilon)b_i-A_i g^*
\le B_i y_i^*
\le (1+\varepsilon)b_i-A_i g^*.
$$
The vector $y_i^*$ also satisfies its original integrality and
variable bounds. Hence it is feasible for the local integer program
\eqref{eq:thm41-equality-local} associated with $g^*$.

Consequently, $g^*$ is not discarded. Since each local program is
optimized exactly,
$$d_i^\top\widehat y_i(g^*)\le d_i^\top y_i^*,
\qquad\text{for every }i\in[N].
$$
The candidate associated with $g^*$ therefore satisfies
\begin{eqnarray*}
 &   c^\top g^*+\sum_{i=1}^N d_i^\top\widehat y_i(g^*)
\le c^\top x^*+\sum_{i=1}^N d_i^\top y_i^*=\operatorname{OPT}.   
\end{eqnarray*}
 The algorithm selects the cheapest retained candidate, so its output
also has objective value no greater than $\operatorname{OPT}$.

\vspace{7pt}
\noindent\emph{Running time.}
Lemma~\ref{lem:grid} gives
$|G|<(r/\varepsilon+2)^r$.
For each grid point, the algorithm solves one local integer program
per scenario. Each local program has at most $s$ integer variables and can be
solved in $(s+1)^{O(s+1)}$ times a fixed polynomial in its encoding length
by standard fixed-dimensional integer programming~\cite{Kannan87}. 
The number of local constraints affects only this polynomial factor. If $s=0$, each local problem requires only checking its constraints.

All computed bounds $U_j$, grid coordinates, and local right-hand
sides have binary encoding length bounded by a polynomial in $L$.
Clearing denominators in the local inequalities does not introduce
additional variables and preserves polynomial encoding length.

For each grid point, summing the local running times over all
explicitly listed scenarios gives $(s+1)^{O(s+1)}L^{O(1)}$.
Since there are at most $(r/\varepsilon+2)^r$ grid points,
the total running time is
\[
(r/\varepsilon+2)^r (s+1)^{O(s+1)}L^{O(1)}.
\]

If $r=0$, no grid construction is needed: the scenarios are already
independent. Solving the original local integer programs exactly
therefore yields an exact global optimum in
$(s+1)^{O(s+1)}L^{O(1)}$ time, which agrees with the claimed bound.

\vspace{7pt}
\noindent\emph{Instances without explicit upper bounds.}
Now suppose that the original instance has no explicit variable
upper bounds, but is feasible and has finite optimum.
Lemma~\ref{lem:nocaps} allows us to impose finite upper bounds on all variables
with nonzero columns and to fix zero-column variables to zero,
while preserving the optimal value and at least one optimal solution. This preprocessing can be performed in polynomial time. 
The resulting upper bounds have polynomial encoding length,
and the number of variables in any block does not increase. 

Applying the bounded-instance algorithm therefore gives the same
relative-error and objective guarantees for the original instance.
The polynomial preprocessing does not change the claimed
parameter dependence.
This completes the proof for equality constraints.

\vspace{8pt}
\noindent\textbf{Packing constraints.}
First consider finite upper bounds and $r\ge1$. Again, reject any negative right-hand side.
For an exactly feasible packing solution,
$A_i x+B_i y_i\le b_i.$ 
Since all coefficients and variables are nonnegative, the same
bounds $U_j$ and the same grid construction remain valid.

For each $g\in G$, replace
\eqref{eq:thm41-equality-local} by
\begin{equation}
\begin{aligned}
\min\quad &d_i^\top y_i\\
\text{s.t.}\quad
&B_i y_i\le(1+\varepsilon)b_i-A_i g,\\
&0\le y_i\le u^i,\qquad y_i\in\mathbb Z^{s_i}.
\end{aligned}
\label{eq:thm41-packing-local}
\end{equation}
Again, discard a grid point if any local program is infeasible;
otherwise combine its exact local optimizers and return the
cheapest candidate (or report original infeasibility if none is retained).

Every retained candidate is integral, satisfies the original
variable bounds, and obeys
\[
A_i g+B_i\widehat y_i(g)\le(1+\varepsilon)b_i,
\qquad\text{for every }i\in[N].
\]

To establish the objective guarantee, consider an original optimal
solution $(x^*,y_1^*,\ldots,y_N^*)$.
Lemma~\ref{lem:grid} provides $g^*\in G$ with
$c^\top g^*\le c^\top x^*$ and
$|A_i(g^*-x^*)|\le\varepsilon b_i$.
For each scenario, 
$$A_i g^*+B_i y_i^*=A_i x^*+B_i y_i^*+A_i(g^*-x^*)\le b_i+\varepsilon b_i
=(1+\varepsilon)b_i.$$
Thus $y_i^*$ is feasible for
\eqref{eq:thm41-packing-local} at $g^*$. 
This grid point is retained, and exact local optimization gives
\[
d_i^\top\widehat y_i(g^*)\le d_i^\top y_i^*,
\qquad\text{for every }i\in[N].
\]
Combining these inequalities with
$c^\top g^*\le c^\top x^*$ shows that the corresponding candidate
has objective value at most $\operatorname{OPT}$.
Selecting the cheapest candidate preserves this guarantee.

The grid size, local variable dimensions, and encoding-length
bounds are the same as in the equality case, so the running time
is unchanged.
When $r=0$, solve the independent local packing programs exactly.
For feasible instances of finite optimum without explicit upper
bounds, apply Lemma~\ref{lem:nocaps} and then the bounded-instance algorithm,
as above.

\vspace{7pt}
Finally, for both equality and packing, the relative allowance
$\varepsilon b_i$ is componentwise no greater than the mixed
allowance $\varepsilon(b_i+\Delta\mathbf 1)$.
Hence, the same algorithms also satisfy $\MM$, with unchanged
objective and variable-domain guarantees.
\end{proof}

\begin{lemma}[Implicit upper bounds for nonnegative packing and equality]
\label{lem:nocaps}
Consider a feasible nonnegative packing or equality instance
without explicit variable upper bounds and with finite optimum.
Let $H$ be the assembled constraint matrix and $z$ the vector
of all variables.
For every nonzero column $H_{\cdot j}$, the bound
$z_j\le U_j:=
\min_{h:H_{hj}>0}
\left\lfloor\frac{b_h}{H_{hj}}\right\rfloor$ 
holds for every exactly feasible solution.
Variables corresponding to zero columns may be fixed to zero.
This preprocessing takes polynomial time, produces bounds of
polynomial binary encoding length, and preserves the optimal value
and at least one optimal solution without increasing any block
dimension.
\end{lemma}

\begin{proof}
For every exactly feasible solution, nonnegativity gives
$H_{hj}z_j\le\sum_k H_{hk}z_k\le b_h$.
Dividing by $H_{hj}>0$ and using integrality yields the stated bounds.

A zero-column variable affects no constraint.
For minimization, its objective coefficient must be nonnegative,
since otherwise feasibility would imply an unbounded objective.
Fixing it to zero therefore preserves feasibility and cannot
increase the objective. Hence, the preprocessing retains at least
one optimal solution and preserves the optimal value. For zero-objective feasibility, the same preprocessing may be performed without a feasibility promise: the nonzero-column bounds hold for every exact feasible point and no zero-column variable is needed for feasibility.

The bounds are computed from input numbers by division, taking
floors, and taking minima, so their computation and binary encoding length are polynomial. No variables or structural rows are added.
\end{proof}

\subsection{Few rows: arbitrarily many local variables}
The preceding theorem requires fixed local \emph{dimension}. The next result instead assumes only a bounded number of local \emph{rows}, thereby allowing many local variables. It invokes the following theorem (stated in the notation needed here).

\begin{theorem}[Brinkop et al.~\cite{Brinkop26}, Theorem 1]\label{thm:brinkop}
For a bounded integer equality program
\[
 \min\set{w^{\mathsf T}v:Mv=q,\ \ell\le v\le u,\ v\in\Z^p},\qquad M\in\mathbb Q^{a\times p},
\]
with a feasible exact optimum, there is an algorithm returning an integral point within the given bounds with objective no greater than that exact optimum and residual at most $\delta\norm{M}_\infty$ in every row. Its running time is $2^{(a/\delta)^{O(a)}}\poly(L)$.
\end{theorem}
We now combine the grid for the global variables from Lemma~\ref{lem:grid} 
with Theorem~\ref{thm:brinkop} to handle scenarios with a bounded
number of rows and arbitrarily many local variables.
\begin{theorem}[Fixed local row count]\label{thm:fixed-row}
For nonnegative two-stage \emph{equality and packing} with $r$ global variables and at most $t$ rows per scenario, a relative resource-augmentation solution satisfying \cref{def:guarantee} can be computed in time
\begin{equation}\label{eq:fixed-row-time}
 \left(\frac{2r}\eps+2\right)^r 2^{(t/\eps)^{O(t)}}L^{O(1)}.
\end{equation}
The number of local variables is unrestricted; for $t=0$ the constraint-free problem is solved directly in polynomial time. The result holds both with finite upper bounds on all variables and, for feasible instances with finite optimum, without explicit variable upper bounds. The scheme also satisfies $\MM$.
\end{theorem}

\begin{proof}
Assume first that all variables have finite integral upper bounds.
We clear denominators in each row if necessary, since positive
row scaling preserves the relative error bound. If any right-hand side is negative, report infeasibility. By nonnegativity,
a row with $b_h=0$ forces every variable with a positive coefficient
in that row to be zero. Similarly, integrality forces $y_j=0$
whenever $B_{hj}>b_h$. We fix every affected variable to zero and substitute it in the constraints (in all scenarios for a shared variable), delete the rows with $b_h=0$,
and check any remaining constant rows directly. These steps
preserve every exactly feasible solution. For the remaining rows,
$b_h\in\Z_{>0}$ and
\begin{equation}\label{eq:local-norm}
  0\le B_{hj}/b_h\le 1.
\end{equation}

Set $\theta=\eps/2$ and construct the grid $G$ from
Lemma~\ref{lem:grid} if $r\ge1$; for $r=0$, take the single empty grid point. For each $g\in G$, fix the global variables
to $g$ and consider each scenario separately, omitting its index.
The local objective is $d^\top y$, with zero cost for the slack
variables. Let $D=\operatorname{diag}(1/b_h)$. After scaling by
$D$, a residual bound of $\theta$ corresponds to a bound of
$\theta b_h$ in the original scale of row $h$.

For each grid point $g$ and each scenario, we run the algorithm
of Theorem~\ref{thm:brinkop} on the scaled local program defined
below, using the stated running-time bound as a cutoff. We discard
$g$ if, for any scenario, the algorithm fails to return within
this time an integral vector satisfying the variable bounds and
the required residual bound. If a scenario has no remaining rows, optimize its local objective directly over its box. If no grid point is retained, report original infeasibility.

\vspace{8pt}
\noindent\textbf{Equality constraints.}
For a fixed $g$, we first allow an error of $\theta b$ in
the original equality, giving
\[
  (1-\theta)b-Ag\le By\le(1+\theta)b-Ag.
\]
Since $By$ is integral, these inequalities are equivalent to
$\alpha\le By\le H$, where
\[
  \alpha_h=\left\lceil(1-\theta)b_h-(Ag)_h\right\rceil,\qquad
  H_h=\left\lfloor(1+\theta)b_h-(Ag)_h\right\rfloor.
\]
The integer $b_h-(Ag)_h$ lies between the two unrounded
endpoints, so $\alpha_h\le b_h-(Ag)_h\le H_h$. In particular,
$H-\alpha\ge0$. Introducing the integer slack vector $z=By-\alpha$,
we obtain the equivalent local constraints
\begin{equation}\label{eq:row-eq-local}
  By-z=\alpha,\qquad 0\le y\le u,\quad 0\le z\le H-\alpha.
\end{equation}

After multiplication by $D$, the equality has matrix
$M=D(B\mid-I)$ and right-hand side $D\alpha$. Every entry of
$DB$ lies in $[0,1]$ by \cref{eq:local-norm}, and each
nonzero entry of $-D$ has absolute value $1/b_h\le1$.
Hence, $\|M\|_\infty\le1$, where the norm denotes the largest
absolute entry. With $\delta=\theta$, every returned candidate
$(\tilde y,\tilde z)$ satisfies
\[
  \bigl\|D(B\tilde y-\tilde z-\alpha)\bigr\|_\infty
  \le\theta\|M\|_\infty\le\theta.
\]
Equivalently, $|B\tilde y-\tilde z-\alpha|\le\theta b$
componentwise. Since $0\le\tilde z\le H-\alpha$, it follows that
\[
  \alpha-\theta b\le B\tilde y\le H+\theta b.
\]
Using $\alpha\ge(1-\theta)b-Ag$ and $H\le(1+\theta)b-Ag$ gives
\[
  (1-2\theta)b\le Ag+B\tilde y\le(1+2\theta)b.
\]
Since $2\theta=\eps$, then every retained candidate satisfies the required equality
error bound.

\vspace{8pt}
\noindent\textbf{Packing constraints.}
Here we initially require $Ag+By\le(1+\theta)b$. By integrality
of $By$, this is equivalent to $By\le H$, where 
$ H_h=\left\lfloor(1+\theta)b_h-(Ag)_h\right\rfloor.$ 
If $H_h<0$ for some $h$, we discard $g$, since $By\ge0$.
Otherwise, setting $z=H-By$ gives the equivalent local system
\begin{equation}\label{eq:row-pack-local}
  By+z=H,\qquad 0\le y\le u,\quad 0\le z\le H.
\end{equation}
The upper bound $z\le H$ follows from $By\ge0$.
As above, the scaled matrix $D(B\mid I)$ has largest absolute
entry at most one. With $\delta=\theta$, every returned
candidate satisfies
\[
  |B\tilde y+\tilde z-H|\le\theta b.
\]
Since $\tilde z\ge0$, the upper residual bound gives
\[
  Ag+B\tilde y\le Ag+H+\theta b
  \le(1+2\theta)b=(1+\eps)b.
\]
This proves the packing guarantee for every retained candidate.

\vspace{8pt}
\noindent\textbf{Objective guarantee.}
The preceding argument bounds the constraint violation at
every retained grid point. We now show that at least one such
point yields a candidate of cost at most $\OPT$.

For the analysis, let $(x^*,y_1^*,\ldots,y_N^*)$ be an optimal
solution of the original instance. By Lemma~\ref{lem:grid} (or by taking the empty point if $r=0$),
there is a point $g^*\in G$ such that
\[
  c^\top g^*\le c^\top x^*
  \qquad\text{and}\qquad
  |A_i(g^*-x^*)|\le\theta b_i,
  \quad\text{for every scenario }i.
\]
Fix a scenario and again suppress its index. In the following,
$\alpha$ and $H$ are evaluated at $g^*$.

For equality, $Ax^*+By^*=b$, so
$|Ag^*+By^*-b|=|A(g^*-x^*)|\le\theta b.
$ 
Consequently, $(By^*)_h$ lies between
$(1-\theta)b_h-(Ag^*)_h$ and $(1+\theta)b_h-(Ag^*)_h$.
Since $(By^*)_h$ is integral, it also lies between $\alpha_h$ and
$H_h$. Thus $z^*=By^*-\alpha$ satisfies $0\le z^*\le H-\alpha$ and
$By^*-z^*=\alpha$.

For packing, $Ax^*+By^*\le b$, so
$
  Ag^*+By^*
  =Ax^*+By^*+A(g^*-x^*)\le(1+\theta)b.
$ 
Taking floors on the right-hand side of
$By^*\le(1+\theta)b-Ag^*$ gives $0\le By^*\le H$.
In particular, $H\ge0$, and $z^*=H-By^*$ satisfies
\cref{eq:row-pack-local} together with $y^*$.

In either case, $(y^*,z^*)$ is feasible for the local integer
program at $g^*$ and has cost $d^\top y^*$. By
Theorem~\ref{thm:brinkop}, the algorithm returns a candidate
whose cost is at most the local optimum and hence at most
$d^\top y^*$. This holds for every scenario, so $g^*$ is retained. 
Restoring the scenario indices, we obtain
$$
  c^\top g^*+\sum_{i=1}^N d_i^\top\tilde y_i(g^*)
  \le c^\top x^*+\sum_{i=1}^N d_i^\top y_i^*
  =\OPT.
$$ 
The algorithm returns a candidate of minimum total cost among
all retained grid points. Its cost is therefore at most $\OPT$,
and it satisfies the constraint bounds proved above.

\vspace{8pt}
\noindent\textbf{Running time and instances without explicit
upper bounds.}
For $r\ge1$, Lemma~\ref{lem:grid} gives fewer than
$(2r/\eps+2)^r$ grid points. For $r=0$, we use a single empty
grid point. Each scaled local integer program has at most $t$
equality rows. The slack variables add columns, and their
bounds are supplied as variable bounds. All constructed
coefficients and bounds have polynomial binary encoding length.
Since the scenarios are explicitly listed, summing the local
running times at a fixed grid point and substituting
$\delta=\eps/2$ gives
$ 2^{(t/\eps)^{O(t)}}L^{O(1)}.
$ 
Multiplying by the number of grid points proves
\cref{eq:fixed-row-time}. The case $t=0$ is solved directly by optimizing over the variable domains. The relative guarantee implies the mixed one.

Finally, consider a feasible instance with finite optimum and
without explicit variable upper bounds. Lemma~\ref{lem:nocaps}
allows us to impose finite upper bounds on the nonzero-column
variables and to fix zero-column variables to zero, while
preserving the optimal value and at least one optimal solution.
This preprocessing takes polynomial time and does not increase
the number of rows in any scenario. The bounded-instance
algorithm therefore gives the same guarantees and running time.
\end{proof}
\begin{corollary}[Best available bound from the two constructions]\label{cor:best}
For nonnegative packing or equality with $r$ global variables, $s$ local variables and $t$ local rows per scenario, one may choose the faster of the two algorithms. The running time is
\[
 L^{O(1)}\min\left\{(r/\eps+2)^r(s+1)^{O(s+1)},\quad
 (2r/\eps+2)^r2^{(t/\eps)^{O(t)}}\right\}.
\]
In particular, bounding either $s$ or $t$ suffices for FPT parameterization together with $r$ and $1/\eps$.
\end{corollary}

\section{Nonnegative covering}\label{sec:cover}
The preceding implicit-cap argument fails for covering: a feasible shared contribution need not be at most the right-hand side. This is why the relative-covering result is presently weaker. Nevertheless, pure covering feasibility is polynomial time and a geometric-grid \emph{optimization} scheme exists.

\begin{proposition}[Exact feasibility of nonnegative packing and covering]\label{prop:trivial-feas}
For nonnegative matrices and nonnegative variable domains, packing feasibility and covering feasibility can be decided in polynomial time, with or without finite upper bounds.
\end{proposition}
\begin{proof}
For packing, if $b\ge0$, the all-zero point is feasible; if some right-hand side is negative, no nonnegative left-hand side can satisfy its row. For covering with finite bounds, the vector of all upper endpoints maximizes each left-hand side and is feasible precisely when any point in the box is feasible. For covering without finite upper bounds, any zero row with positive right-hand side is infeasible, and all other rows can be satisfied by assigning every variable $M=\max\set{1,\norm{b}_\infty}$: each nonzero row has a positive integer coefficient at least one. Rows with nonpositive right-hand side are redundant.
\end{proof}

\begin{lemma}[Covering truncation]\label{lem:covercap}
Let $Hz\ge b$ be a feasible nonnegative covering system with nonnegative costs, no explicit upper bounds, and $b\ge0$. For each nonzero column $j$, imposing the finite bound
\begin{equation}\label{eq:covercap}
 V_j=\max_{h:H_{hj}>0}\left\lceil\frac{b_h}{H_{hj}}\right\rceil
\end{equation}
retains an optimal solution. Zero columns may be set to zero.
\end{lemma}
\begin{proof}
Given any covering-feasible vector $z$, replace $z_j$ by $\min\set{z_j,V_j}$ for each column. Consider a row whose left-hand side decreases. At least one coordinate with positive row coefficient was truncated; the corresponding new term is $H_{hj}V_j\ge b_h$, which covers the entire row by itself. Thus feasibility remains. Truncation cannot increase a nonnegative objective. Zero columns contribute nothing and with nonnegative cost can be set to zero.
\end{proof}

Negative objective coefficients need no extra covering algorithm. If all variables have finite upper bounds, set a negative-cost variable to its upper bound: increasing it preserves covering feasibility and decreases its cost. Subtract its fixed contribution from each right-hand side and delete any row already covered. This reduces the problem to nonnegative costs and nonnegative right-hand sides. For a retained row, its reduced right-hand side $b_h^{\prime}$ satisfies $0<b_h^{\prime}\le b_h$. A relative error of at most $\eps b_h^{\prime}$ therefore meets the original relative allowance after restoring the fixed variables. The fixed contribution to the objective is added back unchanged. If a negative-cost variable is unbounded and the instance is feasible, its objective is unbounded. Thus in the no-caps model, finite optimum implies that all costs are nonnegative, so \cref{lem:covercap} applies.

\begin{theorem}[Relative covering in XP]\label{thm:coverxp}
Consider nonnegative two-stage covering with $r$ global variables and at most $s$ local variables per scenario. After the preceding cost reduction and optional truncation, let $U$ be finite upper bounds for the shared coordinates containing some exact optimum. There is an objective-preserving relative resource-augmentation scheme running in time

\[
 (s+1)^{O(s+1)}\prod_{j=1}^r O\bigl(1+\log_{1+\eps}(1+U_j)\bigr)L^{O(1)}.
\]
Every output of the deterministic scheme has cost at most $\OPT$ and satisfies $A_i x+B_i y_i\ge(1-\eps)b_i$. It works in either variable-domain model, and also satisfies $\MM$. For constant $r$, this is an FPT scheme in $(s,1/\eps)$; with variable $r$, the displayed bound is XP in $(r,s,1/\eps)$. A randomized version replaces the local-dimension factor by $(\log(2+s))^{O(s+1)}$ and achieves the same guarantees with high probability.
\end{theorem}
\begin{proof}
By the preceding reductions, costs and retained right-hand sides are nonnegative and finite upper bounds exist for the variables. Exact infeasibility can be checked using \cref{prop:trivial-feas}. For each global variable $x_j$ form a partition of $\set{0,\dots,U_j}$ into intervals $[a_{j,\ell},d_{j,\ell}]$ for $\ell \in [q_j]$ for a value $q_j \in \mathbb{Z}$ such that $a_{j,\ell}\ge(1-\eps)d_{j,\ell}$. The singleton $[0,0]$ is included. Starting at integer $a\ge1$, choose
\[
 d=\min\set{U_j,\lfloor a/(1-\eps)\rfloor},
\]
and continue at $d+1$. For each pair of successive positive endpoints for which the next endpoint is not truncated at $U_j$, we get
\begin{align*}
    d_{\ell+1} = \lfloor \frac{d_\ell +1}{1-\eps}\rfloor \geq \frac{d_\ell +1}{1-\eps} -1 = \frac{d_\ell + \eps}{1-\eps} \geq \frac{d_\ell}{1-\eps} \ge (1+\eps)d_\ell.
\end{align*}
The last inequality holds since $\nicefrac{1}{1-\eps} = 1 + \nicefrac{\eps}{1-\eps}\geq 1 + \eps$. Therefore, except possibly for the final truncated interval, the positive endpoints grow geometrically by a factor of at least $1+\eps$. Including the singleton $[0,0]$, there are $O(1+\log_{1+\eps}(1+U_j))$ intervals, also when $U_j=0$.

Now, enumerate all combinations of intervals for the global variables
\[
\mathcal B_{\ell}
=\prod_{j=1}^r
[a_{j,\ell_j},d_{j,\ell_j}],
\qquad
\ell\in
[q_1]\times\cdots\times[q_r].
\]

For each combination of intervals $\mathcal{B}_{\ell}$, let $\bar x = (d_{1,\ell_1}, \ldots, d_{r,\ell_r})^T$ and solve all local covering programs at the \emph{upper} shared endpoint:
\begin{equation}\label{eq:coverlocal}
 \min\set{d_i^{\mathsf T}y_i:B_i y_i\ge b_i-A_i\bar x,\quad 0\le y_i\le u^i,\quad y_i\in\Z^{s_i}}.
\end{equation}
Let $a = (a_{1,\ell_1}, \ldots, a_{r,\ell_r})^T$. Discard the interval combination if any of the local programs is infeasible. Output the values $a$ and $y_i$, $i\in[N]$, that minimize $c^Ta + \sum_{i=1}^N{d_i^Ty_i}$ over all retained combinations of intervals.
Since $A_i\ge0$, $a\ge(1-\eps)\bar x$ and $B_i y_i\ge0$, we have
\[
 A_i a+B_i y_i\ge(1-\eps)(A_i\bar x+B_i y_i)\ge(1-\eps)b_i.
\]
Thus, the values $a$ and $y_i$, $i\in[N]$, are a valid solution. In order to show that their cost is at most the exact optimum, let $(x^*,y_1^*, \ldots,y_N^*)^T$ be an optimal solution. Since we considered all possible combinations of intervals, there exists an $\ell \in [q_1]\times\cdots\times[q_r]$ such that $x^*_j \in [a_{j,\ell_j},d_{j,\ell_j}]$ for all $j$. For this combination, the original local solutions are feasible at the upper endpoint, so it is retained. We considered the values $a'$ and $y_i'$, $i\in[N]$ that correspond to this $\ell$ and thus, we obtain $c^Ta' + \sum_{i=1}^N{d_i^Ty_i'} \geq c^Ta + \sum_{i=1}^N{d_i^Ty_i}$. Since $x^*_j \in [a_{j,\ell_j},d_{j,\ell_j}]$ and the costs are nonnegative, we get $c^Tx^* \geq c^Ta'$. Since $(x^*,y_1^*, \ldots,y_N^*)^T$ is an optimal solution such that $A_ix^* + B_iy_i^* \geq b_i \Leftrightarrow B_iy_i^* \geq b_i -A_ix^*$ and $b_i -A_ix^* \geq b_i - A_i\bar x$ for $\bar x = (d_{1,\ell_1}, \ldots, d_{r,\ell_r})^T$, we get that $\sum_{i=1}^N{d_i^Ty_i^*} \geq \sum_{i=1}^N{d_i^Ty_i'}$. In total, we have 
\begin{align*}
c^Tx^* + \sum_{i=1}^N{d_i^Ty_i^*} \geq c^Ta' + \sum_{i=1}^N{d_i^Ty_i'} \geq c^Ta + \sum_{i=1}^N{d_i^Ty_i}.
\end{align*}

There are $O(1+\log_{1+\eps}(1+U_j))$ intervals per coordinate and thus $\prod_{j=1}^r O(1+\log_{1+\eps}(1+U_j))$ combinations for which we solve the local ILPs \eqref{eq:coverlocal}. Kannan's fixed-dimensional algorithm~\cite{Kannan87} solves each in $(s+1)^{O(s+1)}L^{O(1)}$ time, proving the deterministic bound. With the randomized algorithm of Reis and Rothvoss~\cite{ReisR23}, the local-dimension factor can instead be $(\log(2+s))^{O(s+1)}$. Amplifying the success probability of each call and taking a union bound over the scenarios and interval combinations preserves the stated running time up to a polynomial in $L$, because the logarithm of the number of calls is polynomial in $L$. This yields the randomized bound. The cost and feasibility guarantees above hold whenever all local calls are correct.
\end{proof}

\section{Signed coefficients: a robust SAT encoding}\label{sec:signed}
Nonnegativity was essential for \cref{eq:contribution}. We reduce from the NP-complete problem \textsc{3-SAT} \cite{Karp72}. Congruence-based hardness reductions for exact two-stage IPs also appear in \cite{JansenKleinLassota23}; here we establish a gap robust to constraint violations. With arbitrary signs, large positive and negative contributions may cancel. The next construction shows that not even a mixed allowance $\eps(|b|+\D)$ permits the requested FPT guarantee.

\begin{lemma}[Signed bounded gap instance]\label{lem:crt}
From a 3-CNF formula $\Phi$ one can construct in polynomial time a bounded two-stage equality system $Fv=d$ with one global  variable, at most seven local variables and four equality rows per clause, and an integer $P=\norm{F}_\infty$ such that $\norm d_\infty\le2P$ and:
\begin{enumerate}[label=(\roman*)]
\item if $\Phi$ is satisfiable, the system has an exact integral solution;
\item if an integral point in the prescribed box satisfies $\norm{Fv-d}_\infty\le P/20$, then $\Phi$ is satisfiable.
\end{enumerate}
\end{lemma}
\begin{proof}
Index the Boolean variables by $j\in[m]$ and choose pairwise distinct odd primes $p_j$ of polynomial numerical magnitude. The first $m$ odd primes suffice since the $n$-th prime is $O(n\log n)$ \cite{RosserSchoenfeld62}; they can be found by a sieve in polynomial time. Define
\[
 P=\max_j p_j,\qquad Q=\prod_{j=1}^m p_j,\qquad
 a_j=(p_j-1)/2,\qquad m_j=\lfloor P/p_j\rfloor.
\]
The global variable is an integer $X\in[0,Q-1]$. In each clause, for its three occurrences $\ell=1,2,3$, introduce a local bit $t_\ell\in\set{0,1}$ and a quotient $q_\ell\in[0,Q]\cap\Z$. Introduce one local slack $\sigma\in\set{0,1,2}$. If occurrence $\ell$ refers to Boolean variable $j$, impose
\begin{equation}\label{eq:crt-occ}
 m_jX-m_jp_jq_\ell-m_ja_j t_\ell=0.
\end{equation}
For a positive literal set $\lambda_\ell(t)=t$, and for a negative literal set $\lambda_\ell(t)=1-t$. Impose the clause equation
\begin{equation}\label{eq:crt-clause}
 P\left(\sum_{\ell=1}^3\lambda_\ell(t_\ell)-\sigma\right)=P.
\end{equation}
After expanding constants, all matrix coefficients have absolute value at most $P$ and all right-hand sides have absolute value at most $2P$. The clause row has an entry of magnitude $P$, so $\norm F_\infty=P$.

For completeness, let $T_j\in\set{0,1}$ be a satisfying assignment. The Chinese remainder theorem (see, e.g., \cite[Proposition 1]{JansenKleinLassota23}) supplies $X\in[0,Q-1]$ satisfying $X\equiv a_jT_j\pmod{p_j}$ for all $j$. For each occurrence set $t_\ell=T_j$ and $q_\ell=(X-a_jt_\ell)/p_j$. Its numerator is a nonnegative multiple of $p_j$ because $0\le a_j<p_j$ and $0\le X<Q$; moreover $q_\ell\le Q$. Every satisfied clause has one, two, or three true literals. Taking $\sigma$ equal to the number of true literals minus one satisfies \cref{eq:crt-clause}.

For soundness, suppose every residual is at most $P/20$. Two occurrences of variable $j$ with different bits would, after subtraction of their encoding rows, imply
\[
 |m_j(p_j q-p_jq' +a_j(t-t'))|\le P/10.
\]
For $t-t'=\pm1$, the expression on the left is at least $m_j a_j$: an integer multiple of $p_j$ cannot approach $\pm a_j$ more closely than $a_j$. Moreover,
\[
 m_j a_j\ge \frac{P}{2p_j}\cdot\frac{p_j-1}{2}\ge\frac P6,
\]
because $\lfloor P/p_j\rfloor\ge P/(2p_j)$ and $p_j\ge3$. This contradicts $P/10$. Thus all occurrences of each Boolean variable have a common bit. The residual of \cref{eq:crt-clause} is an integer multiple of $P$, so a residual smaller than $P$ forces that row to hold exactly. Each clause consequently has at least one true literal. The formula is satisfied. Finally, $Q$ has polynomial binary length because it is the product of polynomially bounded primes; all construction steps are polynomial time.
\end{proof}

\begin{theorem}[Signed hardness for all three allowances]\label{thm:signed}
Unless $\mathrm P=\mathrm{NP}$, with arbitrary signed coefficients no algorithm with running time $f(k,1/\eps)L^{O(1)}$ can meet the feasibility guarantee in \cref{def:guarantee} for packing, covering, or equality under $\RR$, $\DD$, or $\MM$. This is true for box and no-caps domains, already at a universal constant $k\le16$ and $\eps=1/100$. The same obstruction applies to linear optimization, even with a zero objective.
\end{theorem}
\begin{proof}
For the boxed equality system of Lemma \ref{lem:crt}, $\D=P$ and $|d_h|\le2P$. With $\eps=1/100$, the mixed allowance is at most $3P/100<P/20$. Therefore an approximately feasible point would certify satisfiability. For satisfiable formulas such a point exists (an exact one), while for unsatisfiable formulas no allowable point exists. Hence a gap-feasibility algorithm would decide \textsc{3-SAT}. The individual relative and additive allowances are no greater than the mixed allowance.

To dispense with explicit caps, start from \cref{eq:crt-occ,eq:crt-clause} on nonnegative integer variables. For each occurrence introduce $\tau_\ell\ge0$ and impose $P(t_\ell+\tau_\ell)=P$. Introduce another local variable $\rho\ge0$ and impose $P(\sigma+\rho)=2P$. Their approximate residuals are multiples of $P$, while their mixed allowances are strictly smaller than $P$. Thus every such row holds exactly in a putative approximate solution and enforces $t_\ell\in\set{0,1}$ and $\sigma\in\set{0,1,2}$. The soundness argument never used an upper bound on $X$ or any quotient; completeness still uses the bounded CRT choice. Per scenario there are now eleven local variables and eight equality rows.

To obtain signed packing, replace each equation $g^{\mathsf T}v=h$ by both $g^{\mathsf T}v\le h$ and $-g^{\mathsf T}v\le-h$. To obtain signed covering, reverse the two inequality signs, or equivalently negate the displayed rows. Each original equation is then satisfied with the chosen additive/relative/mixed tolerance precisely when both corresponding inequalities are. The absolute right-hand sides and the coefficient bound remain unchanged, with at most sixteen rows per scenario. Setting all objective coefficients to zero transfers feasibility hardness to optimization, by verifying the output within the claimed time bound as explained after \cref{def:guarantee}.
\end{proof}

\section{Additive hardness with nonnegative coefficients}\label{sec:additive}
The signed gap construction can be converted into nonnegative packing, equality, and covering systems by introducing variable complements. The additive allowance $\eps\D$ is too small to spoil certain high-coefficient pair constraints, so the objective forces these complements to become exact. This explains why nonnegativity alone does not suffice for additive resource augmentation.

\subsection{Complementation and nonnegative packing}
Let $Fv=d$, $0\le v\le U$ be the boxed core of Lemma \ref{lem:crt} and set $P=\norm F_\infty$. Replace every equality by its two signed inequalities $g^{\mathsf T}v\le h$. Let $g^+=\max\set{g,0}$ and $g^-=\max\set{-g,0}$, both coordinatewise. For every original variable $v_j$, create its nonnegative complement $\bar v_j$ in the \emph{same stage}, with the same upper bound $U_j$ if boxes are desired. Replace each signed inequality by
\begin{equation}\label{eq:complement}
 (g^+)^{\mathsf T}v+(g^-)^{\mathsf T}\bar v\le h+(g^-)^{\mathsf T}U.
\end{equation}
In addition impose the pair constraints
\begin{equation}\label{eq:pairpack}
 P(v_j+\bar v_j)\le P U_j
\end{equation}
and maximize $\sum_j(v_j+\bar v_j)$. Shared pair constraints can be repeated in every scenario without changing the solution set. All coefficients lie in $[0,P]$, and $\D=P$ because of the pair rows. There are two global variables, at most fourteen local variables and at most sixteen rows per scenario. The transformed right-hand sides are nonnegative: this follows directly for the two directions of each occurrence row, and for the transformed clause rows they are $2P$ or $3P$; the pair rows also have nonnegative right-hand sides. Therefore zero is exactly feasible. The pair constraints themselves imply finite bounds on all variables in the no-caps version.

\begin{theorem}[Nonnegative packing additive barrier]\label{thm:addpack}
Unless $\mathrm P=\mathrm{NP}$, nonnegative packing \emph{optimization} has no $\DD$ scheme in running time $f(k,1/\eps)L^{O(1)}$, with or without explicit caps. This holds on always-feasible instances with finite optimum and constant block dimensions.
\end{theorem}
\begin{proof}
Set $K=\sum_jU_j$. With $\eps<1$, an approximate solution of the pair row has
\[
 P(v_j+\bar v_j)\le PU_j+\eps P.
\]
Integrality forces $v_j+\bar v_j\le U_j$ exactly, so its profit is at most $K$. If $\Phi$ is satisfiable, Lemma \ref{lem:crt} provides $v$ in its original box; setting $\bar v=U-v$ satisfies all complemented inequalities exactly and achieves profit $K$. The stipulated objective guarantee therefore forces an algorithm to return profit at least $K$, so every pair is tight. Substituting $\bar v=U-v$ into \cref{eq:complement} recovers
\[
 g^{\mathsf T}v\le h+\eps P.
\]
Since the system contains both signed directions for each original equality, all original residuals are at most $\eps P$. At $\eps=1/100$, Lemma \ref{lem:crt} yields a satisfying assignment. If $\Phi$ is unsatisfiable, no approximately feasible solution of profit $K$ exists. Testing the returned profit decides 3-SAT. Feasibility was unconditional and the pair rows also ensure boundedness without explicit caps.
\end{proof}

\subsection{Nonnegative equality feasibility}
\begin{theorem}[Nonnegative equality additive feasibility barrier]\label{thm:addeqfeas}
Unless $\mathrm P=\mathrm{NP}$, nonnegative equality has no $\DD$ feasibility scheme in running time $f(k,1/\eps)L^{O(1)}$, with or without finite caps.
\end{theorem}
\begin{proof}
For each equation $g^{\mathsf T}v=h$ of Lemma \ref{lem:crt}, use the \emph{equality} version of \cref{eq:complement} and add exact-design pair equalities $P(v_j+\bar v_j)=PU_j$. Here $\D=P$ by construction. Under additive error $\eps P<P$, their residuals are integer multiples of $P$ and must vanish. Hence $\bar v=U-v$ and $0\le v\le U$ even when no explicit caps are supplied. The transformed equations then imply $|g^{\mathsf T}v-h|\le\eps P$. Lemma \ref{lem:crt} decodes a satisfying assignment at $\eps=1/100$; conversely a satisfying formula yields an exact solution. Each transformed coefficient and right-hand side is nonnegative and has polynomial binary encoding length. The numbers of global variables, local variables, and rows per scenario remain bounded by constants (two global variables, at most fourteen local variables, and at most twelve rows per scenario). This proves NP-hardness of the required approximate feasibility guarantee.
\end{proof}

\subsection{Nonnegative covering optimization}
\begin{theorem}[Nonnegative covering additive barrier]\label{thm:addcover}
Unless $\mathrm P=\mathrm{NP}$, nonnegative covering minimization has no $\DD$ scheme in $f(k,1/\eps)L^{O(1)}$ time, with or without explicit caps. The hard instances are always feasible, have finite optimum, and have unit objective costs.
\end{theorem}
\begin{proof}
Write the packing system of \cref{eq:complement,eq:pairpack} as $Cz\le d'$, where $z=(v,\bar v)$, and put $\widetilde U=(U,U)$. Inspection of the transformed row types shows $C\widetilde U\ge d'$: for the occurrence rows the positive-coefficient part at its upper endpoint dominates the right-hand side, for the clause rows the left side is $5P$ while the right side is $2P$ or $3P$, and for each pair row $2PU_j\ge PU_j$. Construct the nonnegative covering problem
\begin{equation}\label{eq:cover-from-pack}
 \min\ \one^{\mathsf T}w,\qquad Cw\ge C\widetilde U-d',\quad w\ge0.
\end{equation}
Its RHS is nonnegative; $w=\widetilde U$ is exactly feasible. Coefficients remain at most $P$, with $\D=P$ by the pair rows. The pair rows become $P(w_j+w_{\bar j})\ge PU_j$. Under additive error $\eps P<P$, integrality forces each pair sum to be at least $U_j$, so every augmented candidate has cost at least $K=\sum_jU_j$.

If $\Phi$ is satisfiable, a packing solution $z$ of profit $K$ gives an exact covering solution $w=\widetilde U-z$ of cost $K$. The objective guarantee thus forces an augmented output with cost at most $K$, and every pair sum must equal $U_j$. It follows that $0\le w\le\widetilde U$ even without caps. The point $z=\widetilde U-w$ is nonnegative, has packing profit $K$, and obeys $Cz\le d'+\eps P\one$. The soundness proof of \cref{thm:addpack} now decodes a satisfying assignment. Hence an unsatisfiable formula cannot produce an augmented covering solution of cost $K$, and the returned cost decides 3-SAT. Explicit caps $w\le\widetilde U$ may be imposed without changing completeness or soundness.
\end{proof}

\begin{corollary}[Consequences for exact optimization and smaller allowances]\label{cor:exact}
The nonnegative packing, covering, and equality optimization problems are NP-hard for a fixed two-stage block dimension, even with unrestricted numerical matrix coefficients. A running time $f(k)L^{O(1)}$ for exact optimization would contradict the preceding additive hardness theorems. The additive hardness results also apply to any rowwise allowance componentwise no larger than $\eps\D$, including simultaneous relative-and-additive error.
\end{corollary}
\begin{proof}
An exact algorithm is, in particular, an additive resource-augmentation algorithm. For equality \emph{optimization}, hardness may be inferred directly from the exact-feasibility hardness and the zero-objective convention, or from the sharper always-feasible result proved in the next section. A smaller allowance cannot invalidate the soundness of the reductions.
\end{proof}

\section{A sharper always-feasible additive obstruction}\label{sec:sharper}
The nonnegative equality feasibility barrier in Theorem~\ref{thm:addeqfeas} is strong as a \emph{feasibility} statement, but the underlying exact system is infeasible on a false SAT formula. For nonnegative equality \emph{optimization}, a different reduction has a stronger promise: every output instance is exactly feasible, and the block dimensions are smaller. Its purpose is to ensure that an objective value of zero is robust even after additive augmentation.

\begin{theorem}[Additive equality optimization with one global  variable]\label{thm:sharp-add}
Unless $\mathrm P=\mathrm{NP}$, no $f(r,t,s,1/\eps)L^{O(1)}$ algorithm can, on all \emph{exactly feasible}, nonnegative, bounded two-stage equality instances, output an integral point within the original bounds such that
\[
 \norm{A_i\hat x+B_i\hat y_i-b_i}_\infty\le\eps\D\quad(i\in[N]),
 \qquad F(\hat x,\hat y)\le\OPT.
\]
This already holds with $r=1$, $t=7$, $s=11$, $\eps=1/16$, and the same global column in every scenario. The instances are guaranteed to be exactly feasible, and the objective assigns unit cost to one binary local variable per scenario and zero cost to all other variables.
\end{theorem}
\begin{proof}
Let $\Phi$ be a 3-CNF formula with variables $v_1,\ldots,v_m$, $m\ge2$, and clauses indexed by $i$. Put
\[
 \begin{aligned}
 F_0&=m!, & p_j&=1+(m+j)F_0, & h_j&=(p_j-1)/2,\\
 \D&=p_m, & H&=\prod_{j=1}^m p_j, & R&=H+\D.
 \end{aligned}
\]
The odd numbers $p_j$ are pairwise coprime even though we do not require them to be prime. Indeed, a common divisor of $p_j$ and $p_k$ divides $(j-k)F_0$ and is relatively prime to $F_0$; hence it divides $|j-k|$. Since $1\le |j-k|\le m-1$, the integer $|j-k|$ divides $F_0=m!$.
Thus, the common divisor also divides $F_0$. As it is coprime to
$F_0$, it must equal $1$. Furthermore
\begin{equation}\label{eq:half-modulus}
 h_j\ge h_1=\frac{(m+1)F_0}{2}>\frac{1+2mF_0}{4}=\frac\D4.
\end{equation}

Create one global variable $x\in[0,H-1]\cap\Z$. Clause $i$ has three occurrences $\ell=1,2,3$, where $j(i,\ell)$ denotes the index of its Boolean variable. Its eleven local variables are
\[
 q_{i1},q_{i2},q_{i3},\quad z_{i1},z_{i2},z_{i3},\quad
 \bar z_{i1},\bar z_{i2},\bar z_{i3},\quad a_i,\tau_i.
\]
Impose $0\le q_{i\ell}\le R$, $z_{i\ell},\bar z_{i\ell},a_i\in\set{0,1}$ and $0\le\tau_i\le3$, all integral. Set $\lambda_{i\ell}=z_{i\ell}$ for a positive literal and $\lambda_{i\ell}=\bar z_{i\ell}$ for a negative literal. The seven equations are
\begin{align}
 x+p_{j(i,\ell)}q_{i\ell}+h_{j(i,\ell)}z_{i\ell}&=R
 &&(\ell=1,2,3),\label{eq:sharp-occ}\\
 \D(z_{i\ell}+\bar z_{i\ell})&=\D
 &&(\ell=1,2,3),\label{eq:sharp-complement}\\
\D\left(\sum_{\ell=1}^3\lambda_{i\ell}+a_i+\tau_i\right)&=4\D.\label{eq:sharp-clause}
\end{align}
Minimize $\sum_i a_i$. The nonzero coefficients in the first three equations of each scenario are $1$, $p_j$, and $h_j$, all of which are at most
$p_m$. All nonzero coefficients in the remaining four equations are equal to $\D=p_m$. Hence, the largest entry of the constraint matrix is indeed $\D$. The global column is $(1,1,1,0,0,0,0)^{\mathsf T}$ in every scenario.

\vspace{7pt}
\noindent\emph{Completeness and unconditional feasibility.}
We first show that every Boolean assignment gives rise to
an exactly feasible solution of the constructed IP, and that
a satisfying assignment yields a solution of objective value zero.

Fix an arbitrary Boolean assignment
$z_j\in\set{0,1}$ for $j\in[m]$.
For each occurrence of Boolean variable $j$ in the formula,
we assign the same value $z_j$ to its corresponding local variable.
More precisely, for each scenario $i$ and each $\ell\in[3]$, set
\[
 z_{i\ell}=z_{j(i,\ell)},\qquad
 \bar z_{i\ell}=1-z_{i\ell}.
\]
This immediately satisfies \cref{eq:sharp-complement}.

We next show that a single value of the global variable $x$
can simultaneously satisfy all encoding equations with suitable
choices of the local variables $q_{i\ell}$.
For each occurrence of Boolean variable $j$, the corresponding
encoding equation requires
$x+p_jq_{i\ell}+h_jz_j=R.$ 
Since $q_{i\ell}$ must be integral, this imposes the congruence
$x\equiv R-h_jz_j\pmod{p_j}.$
 
All occurrences of the same Boolean variable impose the same
congruence, regardless of the clauses in which they appear
or whether the corresponding literals are positive or negative.
Thus, it suffices to find a common solution to the following
$m$ congruences:
\[
 x\equiv R-h_jz_j\pmod{p_j}
 \qquad (j\in[m]).
\]
Since $p_1,\ldots,p_m$ are pairwise coprime, the Chinese
remainder theorem guarantees the existence of such an integer
$x\in[0,H-1]$, where $H=\prod_{j=1}^m p_j$.

For each $i$ and $\ell$, write $j=j(i,\ell)$ and set
\[
 q_{i\ell}=\frac{R-x-h_jz_{i\ell}}{p_j}.
\]
The above congruences guarantee that $q_{i\ell}$ is integral.
Moreover, since $R=H+\D$, $0\le x\le H-1$, and
$z_{i\ell}\in\set{0,1}$, we have
$ 0<\D+1-h_j
 \le R-x-h_jz_{i\ell}
 \le R.$ 
Hence $0\le q_{i\ell}\le R$, and all encoding equations
and their associated variable bounds are satisfied.

It remains to satisfy \cref{eq:sharp-clause}.
For each scenario $i$, let
\[
 T_i=\sum_{\ell=1}^3\lambda_{i\ell}
 \in\set{0,1,2,3}
\]
denote the number of true literals in clause $C_i$ under
the chosen Boolean assignment.
Recall that \cref{eq:sharp-clause} is equivalent to
\[
 T_i+a_i+\tau_i=4.
\]
If $C_i$ is satisfied, then $T_i\ge1$, and we set
\[
 a_i=0,\qquad \tau_i=4-T_i\in\set{1,2,3}.
\]
Otherwise, $T_i=0$, and we set
\[
 a_i=1,\qquad \tau_i=3.
\]
In either case, the clause equation and the variable bounds
are satisfied.

Consequently, every Boolean assignment gives rise to an
exactly feasible solution of the constructed IP whose objective
value equals the number of clauses unsatisfied by that assignment.
In particular, the constructed IP is exactly feasible for
every formula $\Phi$, whether or not $\Phi$ is satisfiable.
If $\Phi$ is satisfiable, choosing a satisfying assignment
gives $a_i=0$ for every $i$. Since the objective is nonnegative,
we obtain $\OPT=0$.

\vspace{7pt}
\noindent\emph{Robust soundness.}
We now show that even under additive resource augmentation,
the existence of a solution of objective value zero implies
that $\Phi$ is satisfiable.

Let $\eps=1/16$ and consider an arbitrary integral solution
satisfying all variable bounds and violating each equality
by at most $\eps\D$ in absolute value.

We first observe that the complement and clause equations
must still hold exactly.
Indeed, the augmented versions of
\cref{eq:sharp-complement,eq:sharp-clause} imply
\[
 \left|\D(z_{i\ell}+\bar z_{i\ell})-\D\right|
 \le\eps\D
\]
and
\[
 \left|
 \D\left(\sum_{\ell=1}^3\lambda_{i\ell}+a_i+\tau_i\right)
 -4\D
 \right|
 \le\eps\D.
\]
Dividing both inequalities by $\D$ yields
\[
 |z_{i\ell}+\bar z_{i\ell}-1|\le\frac1{16}
\]
and
\[
 \left|\sum_{\ell=1}^3\lambda_{i\ell}+a_i+\tau_i-4\right|
 \le\frac1{16}.
\]
Since all variables are integral, the left-hand sides are
nonnegative integers and must therefore be zero. Hence
\[
 \bar z_{i\ell}=1-z_{i\ell}
 \qquad\text{and}\qquad
 \sum_{\ell=1}^3\lambda_{i\ell}+a_i+\tau_i=4.
\]

Suppose that the objective value is zero.
Since $a_i\in\set{0,1}$ and $\sum_i a_i=0$, we have
$a_i=0$ for every $i$. Consequently,
\[
 T_i=\sum_{\ell=1}^3\lambda_{i\ell}
 =4-\tau_i\ge1,
\]
where the inequality follows from $\tau_i\le3$.
Thus, each clause contains at least one true literal
under its local assignment.

However, the same Boolean variable may occur in several
clauses and is represented by a separate local variable
for each occurrence.
To obtain a single Boolean assignment satisfying all clauses
simultaneously, it remains to show that all local variables
representing the same Boolean variable have the same value,
even under the allowed additive violation.

Consider any two occurrences of the same Boolean variable $j$,
say $(i,\ell)$ and $(i',\ell')$, with
\[
 j(i,\ell)=j(i',\ell')=j.
\]
For simplicity, write
\[
 z=z_{i\ell},\quad z'=z_{i'\ell'},\quad
 q=q_{i\ell},\quad q'=q_{i'\ell'}.
\]
Since both occurrences correspond to the same Boolean
variable, their encoding equations use the same coefficients
$p_j$ and $h_j$ as well as the same global variable $x$.
Their augmented constraints are therefore
\[
 |x+p_jq+h_jz-R|\le\eps\D
\]
and
\[
 |x+p_jq'+h_jz'-R|\le\eps\D.
\]
Subtracting the two residuals and applying the triangle
inequality gives
\begin{align*}
 |p_j(q-q')+h_j(z-z')|
 &\le |x+p_jq+h_jz-R|+|x+p_jq'+h_jz'-R|\\
 &\le 2\eps\D
 =\frac{\D}{8}.
\end{align*}

Suppose, for a contradiction, that $z\ne z'$.
Since $z,z'\in\set{0,1}$, we have $z-z'=\pm1$.
We claim that
\[
 |p_j(q-q')+h_j(z-z')|\ge h_j.
\]
Indeed, if $q=q'$, then the left-hand side is exactly $h_j$.
Otherwise, the integrality of $q$ and $q'$ implies
$|q-q'|\ge1$. Using $p_j=2h_j+1$, we obtain
\begin{align*}
 |p_j(q-q')+h_j(z-z')|
 \ge p_j|q-q'|-h_j\ge p_j-h_j=h_j+1>h_j.
\end{align*}
In either case, by \cref{eq:half-modulus}, we have
\[
 |p_j(q-q')+h_j(z-z')|
 \ge h_j>\frac{\D}{4}>\frac{\D}{8},
\]
contradicting the above upper bound.
Therefore, $z=z'$.

It follows that all occurrences of each Boolean variable $j$
have a common value, which we denote by $z_j$.
For variables that do not occur in any clause, we may choose
their values arbitrarily.
Since $\bar z_{i\ell}=1-z_{i\ell}$, each $\lambda_{i\ell}$
correctly represents the truth value of its corresponding
literal under this common Boolean assignment.
Moreover, $T_i\ge1$ for every $i$, so every clause is satisfied.
Hence $\Phi$ is satisfiable.

\vspace{7pt}
\noindent\emph{Completing the reduction.}
The reduction can be performed in polynomial time.
Since $F_0=m!$ and $p_j=1+(m+j)F_0$, each $p_j$ has
$O(m\log m)$ bits. Furthermore,
\[
 \log H=\sum_{j=1}^m\log p_j=O(m^2\log m).
\]
Thus, all coefficients, right-hand sides, and variable
bounds have polynomial binary encoding length.
Since we introduce one scenario per clause, each containing
a constant number of variables and constraints, the total
encoding length of the constructed IP is polynomial in
the size of $\Phi$.

Suppose that an additive resource-augmentation algorithm
with the claimed running time exists.
Since the constructed IP is always exactly feasible,
we can apply the algorithm to every instance produced by
the reduction.

If $\Phi$ is satisfiable, then $\OPT=0$ by completeness.
The objective guarantee of the algorithm, together with
the nonnegativity of the objective, implies that the returned
solution has objective value zero.

If $\Phi$ is unsatisfiable, robust soundness implies that
every integral solution satisfying the variable bounds and
the allowed additive violation has objective value at least one.

Consequently, $\Phi$ is satisfiable if and only if the
algorithm returns a solution of objective value zero.
Since $r=1$, $t=7$, $s=11$, and $1/\eps=16$ are fixed
constants, the claimed running time is polynomial in the
input size. We could therefore decide \textsc{3-SAT}
in polynomial time, contradicting $\mathrm{P}\ne\mathrm{NP}$.
\end{proof}

\begin{remark}[Comparison of the hardness results]
\label{rem:comparison}
Theorem~\ref{thm:sharp-add} establishes hardness for
nonnegative equality optimization even when the instance
is guaranteed to be exactly feasible and the block dimensions
are small. In fact, any Boolean assignment yields an exactly
feasible solution of the constructed IP. The hardness arises
from the requirement that the returned solution have objective
value at most $\OPT$ under the allowed additive violation.

Theorem~\ref{thm:addeqfeas} establishes hardness for
nonnegative equality feasibility alone, without imposing
any objective guarantee. Its reduction distinguishes between
instances that are exactly feasible and instances that remain
infeasible even under the allowed additive violation.

The hardness results for nonnegative packing and covering
further address the corresponding inequality constraints,
including instances without explicit variable upper bounds.
\end{remark}

\section{Relative hardness for signed equalities with unit
right-hand sides}\label{sec:unitrhs}

Theorem~\ref{thm:signed} establishes hardness even under
mixed resource augmentation with $\eps=1/100$, allowing
right-hand sides of either sign. We now show that relative
resource augmentation remains hard even when every
right-hand side is equal to one and $\eps=1/2$.
To this end, we adapt the reduction from
Theorem~\ref{thm:sharp-add} by allowing negative coefficients
in the constraint matrix.

\begin{theorem}[Signed equalities with unit right-hand sides]
\label{thm:rhs1}
Unless $\mathrm{P}=\mathrm{NP}$, no algorithm with running
time $f(r,t,s,1/\eps)L^{O(1)}$ can provide a relative
resource-augmentation solution for signed two-stage
equality optimization. This hardness result holds even for $\eps=1/2$ on instances
that are guaranteed to be exactly feasible and have a
nonnegative objective. There is a single global variable
($r=1$), each scenario has $t=7$ equality constraints
and $s=11$ local variables, and every right-hand-side
entry is equal to one.
\end{theorem}

\begin{proof}
We use the same $\textsc{3-SAT}$ instance $\Phi$ and
notation as in the proof of Theorem~\ref{thm:sharp-add}.
In particular, we retain the pairwise coprime integers
$p_1,\ldots,p_m$ and set
\[
 h_j=\frac{p_j-1}{2},
 \qquad
 H=\prod_{j=1}^m p_j.
\]

\vspace{7pt}
\noindent\emph{Construction.}
Introduce a single shared integer variable
$0\le x\le H-1$.
For each clause $C_i$, introduce one scenario with the
following eleven local variables:
\[
\begin{aligned}
 &q_{i\ell}\in\set{0,\ldots,H},
 \quad z_{i\ell},\bar z_{i\ell}\in\set{0,1}
 &&(\ell=1,2,3),\\
 &a_i\in\set{0,1},
 \quad \tau_i\in\set{0,1,2,3}.
\end{aligned}
\]
As in the proof of Theorem~\ref{thm:sharp-add},
$j(i,\ell)$ denotes the index of the Boolean variable
corresponding to the $\ell$-th literal of $C_i$, and
$\lambda_{i\ell}$ denotes $z_{i\ell}$ or $\bar z_{i\ell}$
depending on whether the literal is positive or negative,
respectively.

The seven equality constraints of scenario $i$ are
\begin{align}
 x-p_{j(i,\ell)}q_{i\ell}
 -h_{j(i,\ell)}z_{i\ell}
 &=1 &&(\ell=1,2,3),
 \label{eq:unit-encoding}\\
 z_{i\ell}+\bar z_{i\ell}
 &=1 &&(\ell=1,2,3),
 \label{eq:unit-complement}\\
 \sum_{\ell=1}^3\lambda_{i\ell}+a_i-\tau_i
 &=1.
 \label{eq:unit-clause}
\end{align}
The objective is to minimize
$ \sum_i a_i.$

\vspace{7pt}
\noindent\emph{Effect of relative resource augmentation.}
Observe that all constraint coefficients are integral
and every right-hand side is equal to one.
Consequently, for any integral solution, the residual
of each equality is an integer.
Since $\eps=1/2$, the relative error allowed in each
row is
$ \eps |b_h|=\frac12.$ 
An integer residual with absolute value at most $1/2$
must be zero. Hence every integral solution satisfying
the relative error guarantee satisfies all equality
constraints exactly.

It therefore suffices to show that the constructed IP
is always feasible and has optimal value zero if and
only if $\Phi$ is satisfiable.

\vspace{7pt}
\noindent\emph{Completeness and unconditional feasibility.}
Fix an arbitrary Boolean assignment
$z_j\in\set{0,1}$ for $j\in[m]$.
For each scenario $i$ and each $\ell\in[3]$, set
\[
 z_{i\ell}=z_{j(i,\ell)},\qquad
 \bar z_{i\ell}=1-z_{i\ell}.
\]
This satisfies \cref{eq:unit-complement}.

Since $p_1,\ldots,p_m$ are pairwise coprime, the Chinese
remainder theorem guarantees the existence of an integer
$x\in[0,H-1]$ satisfying
\[
 x\equiv 1+h_jz_j\pmod{p_j}
 \qquad (j\in[m]).
\]
For each $i$ and $\ell$, write $j=j(i,\ell)$ and set
\[
 q_{i\ell}=\frac{x-1-h_jz_{i\ell}}{p_j}.
\]
The above congruences guarantee that $q_{i\ell}$ is integral.
Moreover, since
\[
 1\le 1+h_jz_j\le 1+h_j
 =\frac{p_j+1}{2}<p_j,
\]
the quantity $1+h_jz_j$ is the least nonnegative residue
of $x$ modulo $p_j$. Since $x\ge0$, it follows that
\[
 x\ge 1+h_jz_j.
\]
Together with $x\le H-1$, this implies
$0\le q_{i\ell}<H$.
Thus, all encoding equations \cref{eq:unit-encoding}
and the associated variable bounds are satisfied.

Let
\[
 T_i=\sum_{\ell=1}^3\lambda_{i\ell}
 \in\set{0,1,2,3}
\]
denote the number of true literals in clause $C_i$
under the chosen assignment.
The clause equation \cref{eq:unit-clause} becomes
\[
 T_i+a_i-\tau_i=1.
\]
If $T_i\ge1$, set
\[
 a_i=0,\qquad \tau_i=T_i-1.
\]
Otherwise, set
\[
 a_i=1,\qquad \tau_i=0.
\]
In either case, the clause equation and all variable
bounds are satisfied.

Consequently, the constructed IP is exactly feasible
for every formula $\Phi$.
If $\Phi$ is satisfiable, choosing a satisfying assignment
gives $T_i\ge1$ and hence $a_i=0$ for every $i$.
Since the objective is nonnegative, we obtain $\OPT=0$.

\vspace{7pt}
\noindent\emph{Soundness.}
Suppose that an integral solution satisfying the relative
error guarantee has objective value zero.
As observed above, all equality constraints hold exactly.

We first show that all occurrences of the same Boolean
variable have consistent values.
Consider any two occurrences $(i,\ell)$ and $(i',\ell')$
of Boolean variable $j$.
By \cref{eq:unit-encoding}, we have
\[
 x\equiv 1+h_jz_{i\ell}\pmod{p_j}
 \qquad\text{and}\qquad
 x\equiv 1+h_jz_{i'\ell'}\pmod{p_j}.
\]
Subtracting these congruences yields
$h_j(z_{i\ell}-z_{i'\ell'})
 \equiv0\pmod{p_j}.$
If $z_{i\ell}\ne z_{i'\ell'}$, then
$z_{i\ell}-z_{i'\ell'}=\pm1$, which would imply
that $p_j$ divides $h_j$.
This is impossible since $0<h_j<p_j$.
Hence $z_{i\ell}=z_{i'\ell'}$.
Thus, the local variables define a consistent Boolean
assignment to all variables appearing in $\Phi$.
By \cref{eq:unit-complement}, each $\lambda_{i\ell}$
correctly represents the truth value of its corresponding
literal under this assignment.

Since the objective value is zero and all $a_i$ are
nonnegative, we have $a_i=0$ for every $i$.
It follows from \cref{eq:unit-clause} that
$ T_i=\sum_{\ell=1}^3\lambda_{i\ell}
 =1+\tau_i\ge1.$ 
Hence every clause is satisfied, and $\Phi$ is satisfiable.

\vspace{7pt}
\noindent\emph{Completing the reduction.}
As in the proof of Theorem~\ref{thm:sharp-add}, all
coefficients and variable bounds have polynomial binary
encoding length, and the reduction can be performed in
polynomial time.

If $\Phi$ is satisfiable, then $\OPT=0$, and the objective
guarantee forces the algorithm to return a solution of
objective value zero.
If $\Phi$ is unsatisfiable, every solution satisfying
the relative error guarantee has objective value at
least one.

Thus, testing whether the returned objective value is
zero decides \textsc{3-SAT}.
Since $r=1$, $t=7$, $s=11$, and $1/\eps=2$ are fixed
constants, the claimed running time is polynomial in
the input size, contradicting $\mathrm{P}\ne\mathrm{NP}$.
\end{proof}

\section{Further consequences and relation to exact algorithms}\label{sec:connections}
\subsection{What changes when the RHS is not too large?}
Additive hardness is a statement about a coefficient-independent parameterization, not a claim that the additive model is always harder to handle. A controlled RHS-to-coefficient ratio permits the relative result to imply an additive one.

\begin{corollary}[Additive error with a load parameter]\label{cor:beta}
Let $\D>0$, $b\ge0$, and $\beta=\max\set{1,\norm b_\infty/\D}$. Nonnegative packing and equality admit a $\DD$ scheme with running time
\[
 \left(\frac{r\beta}{\eps}+2\right)^r(s+1)^{O(s+1)}L^{O(1)},
\]
and analogously the few-row bound with $\eps$ replaced by $\eps/\beta$. The objective and domain guarantees are unchanged. When $\beta$ is bounded in terms of the desired parameters, these are FPT schemes for additive error.
\end{corollary}
\begin{proof}
Run a relative scheme with accuracy $\eps/\beta$. Its row error is at most $(\eps/\beta)b_h\le\eps\D$. Substitution in \cref{eq:fixed-col-time,eq:fixed-row-time} gives the claimed bounds. If $\D=0$, constraints are independent of all variables and the finite-optimum case can be handled directly.
\end{proof}

\subsection{Mixed and simultaneous allowances}
The following observations prevent incorrect transfers of the lower bounds between error models.
\begin{enumerate}[label=(\alph*)]
\item Since $\eps|b_h|\le\eps(|b_h|+\D)$ and also $\eps|b_h|\le\eps\max\set{|b_h|,\D}$, every $\RR$ algorithm immediately satisfies $\MM$ and the rowwise-maximum variant.
\item Signed hardness was shown for the \emph{larger} allowance $\MM$, so it implies hardness for $\RR$, $\DD$, and the rowwise-maximum allowance.
\item Requiring both relative and additive error means the \emph{smaller} allowance $\eps\min\set{|b_h|,\D}$. The nonnegative additive hardness results remain in force; pure nonnegative packing and covering feasibility nevertheless remain polynomial-time.
\item The nonnegative-covering $\RR$ and $\MM$ FPT cases are \emph{not} settled by nonnegative-covering $\DD$ hardness. In general neither $\eps b_h$ nor $\eps\D$ dominates the other across all inputs.
\end{enumerate}

\subsection{Exact parameter dependence and integer-hull methods}
When the coefficient magnitude is itself a parameter, exact FPT algorithms for two-stage integer programs are known. In particular, the bounded-equality algorithm of Ligthart \cite[Theorem 1.2]{Ligthart26} exploits periodic convexity of value functions and extends to separable convex objectives. In the notation of our model, with $\D_{\mathrm{loc}}=\max_i\norm{B_i}_\infty$, $\overline\D_{\mathrm{loc}}=\max\set{1,\D_{\mathrm{loc}}}$, and $W=\log(2+\max_j(u_j-\ell_j))$ for the assembled variable bounds $\ell,u$, the result is reported in the arithmetic/objective-comparison model with parameter dependence
\[
 2^{O\left(r(\sqrt t\,\overline\D_{\mathrm{loc}})^t+r^2\log(2r)\right)}
 \,(s+1)\log^{O(1)}(2+s)\,N\,W^{O(1)}.
\]
For scenarios with differing dimensions, zero-padding rows and fixing padded variables to zero gives uniform dimensions. After conversion of packing to equality with one nonnegative local slack per row, or covering with one local surplus per row, imposing polynomial-bit upper bounds on these variables from the original box yields exact algorithms parameterized by $r,s,t,\D_{\mathrm{loc}}$ for bounded instances. In the uniform regime $r,s,t\le k$ and $\overline\D=\max\set{1,\D}$, a convenient arithmetic-model upper bound is
\begin{equation}\label{eq:exactdep}
 2^{O\left(k(\sqrt k\,\overline\D)^k+k^2\log(2k)\right)}\,N L^{O(1)}.
\end{equation}
These are \emph{exact} bounds with coefficient dependence and do not compete directly with coefficient-independent \emph{approximation} schemes. The difference between counting arithmetic operations and bit complexity is material; the displayed dependence is stated in the former model, as in the cited source. The ESA 2021 proximity approach \cite{CslovjecsekESA21} and the tight double-exponential lower bounds for exact two-stage IP \cite{JansenKleinLassota23} provide complementary context.

Eisenbrand and Rothvoss \cite{EisenbrandRothvoss26} obtain descriptions of local integer hulls that depend affinely on the right-hand side after fixing a matrix-dependent residue class. This permits two-stage formulations with shared integer coordinates and independent local reconstruction, but the residue modulus and formulation complexity retain coefficient dependence. Likewise the deep-cone method of Cslovjecsek et al. \cite{CslovjecsekLarge25} depends on the lattice generated by the columns. Neither is a direct replacement for the nonnegative contribution bound \cref{eq:contribution}. The signed and additive barriers show why one cannot simply remove all coefficient-dependent lattice information while allowing only $\eps\D$ error.

\section{Conclusions and precise open question}\label{sec:conclusion}
The strongest overlapping positive algorithm is the short objective-favorable grid paired with fast fixed-dimensional local integer optimization, giving $(r/\eps+2)^r(s+1)^{O(s+1)}L^{O(1)}$ for nonnegative packing and equality. An alternative algorithm uses bounded local \emph{row count}, not local dimension, and therefore permits arbitrarily many local variables. The one-sided slack observation gives that latter alternative for packing as well as equality. Both are independent of the numerical coefficient bound and preserve integrality, all variable bounds, and an objective no worse than the original exact optimum.

The lower bounds delineate the scope of these schemes. Additive error measured as $\eps\D$ is insufficient for nonnegative packing and covering optimization and for nonnegative equality feasibility; even always-feasible nonnegative equality optimization is hard with one global variable and seven rows. Signed matrices are hard already for approximate feasibility, including the mixed error allowance. The additive packing and covering reductions do not automatically exclude algorithms that also permit a positive multiplicative loss in objective value. The zero-optimum equality-optimization reduction in \cref{thm:sharp-add}, however, also rules out any finite multiplicative loss for its nonnegative minimization objective, because such a guarantee still forces output cost zero on satisfiable inputs.

\paragraph{Remaining question.} For nonnegative two-stage \emph{covering optimization}, with $r$ global variables, at most $s$ local variables per scenario, and error $\eps b$ (or $\eps(b+\D)$), does an objective-preserving scheme with running time $f(r,s,1/\eps)L^{O(1)}$ exist? The geometric-grid argument proves only $L^{O(r+1)}$ dependence; the additive obstruction does not settle this question. Possible advances would have to avoid enumerating $r$ independent logarithmic coordinate scales, or show why such a dependence is inevitable under an appropriate complexity assumption.

\section*{AI disclosure}
The results of this paper were obtained with the help of ChatGPT Pro 5. 
Hua Chen used OpenAI's ChatGPT 6 Astra to assist in developing the results presented in Sections 4, 8, and 9. She subsequently checked the mathematical arguments in these sections and revised the proofs and exposition with the assistance of ChatGPT. Corinna Wambsganz used OpenAI's ChatGPT 6 Astra to assist in developing the results presented in Sections 3 and 5. She subsequently checked the mathematical arguments in these sections and revised the proofs and exposition with the assistance of ChatGPT.
\bibliography{bib}
\end{document}